\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,graphicx,array}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor,tikz}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,pdfstartview=FitH]{hyperref}
\hypersetup{pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\pdftrailerid{}
\input glyphtounicode
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\title[An error in Ptolemy's eclipse theory]{A 1,880-Year-Old Error in Ptolemy's Eclipse Theory}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026.\quad DOI \href{https://doi.org/10.5281/zenodo.25812780}{10.5281/zenodo.25812780}}
\definecolor{sea}{RGB}{27,74,117}
\definecolor{rust}{RGB}{170,53,37}
\definecolor{sun}{RGB}{248,186,61}
\definecolor{night}{RGB}{40,53,73}
\tikzset{every picture/.style={font=\sffamily\footnotesize,text=night,line cap=round}}
\begin{document}
\begin{abstract}
In the \emph{Almagest}, Ptolemy claims that an observer at Rhodes can
see two solar eclipses separated by as little as 205 days and 12 hours,
the shortest possible interval of seven lunar months in his theory.
He places the first conjunction at sunrise and the second at
sunset. His argument overlooks a constraint on daylight. The interval
requires twelve hours between the two local times, but at Rhodes the
morning and afternoon in question add up to about eleven hours and
thirty-nine minutes. For these solar positions, no choice of starting
hour at any northern latitude puts both solar centres on or above the
horizon at conjunction. Although Ptolemy's argument has been examined
by commentators from Pappus to Neugebauer, we have found no previous
demonstration of the geometric incompatibility underlying his calculation.
We then test whether an observer could still see
partial phases of both eclipses. In a reconstruction of Ptolemy's solar
and lunar models, the shortest pair fails from the equator through
$49^\circ$ N. When the interval is allowed to vary, a numerical search
suggests a lower latitude limit near $32.9^\circ$ N for visibility of
both eclipses. Lean~4 verifies the horizon obstruction. Integer interval
arithmetic certifies the exclusion of partial phases.
\end{abstract}
\maketitle

\section{A time constraint on the parallax argument}
Writing in the mid-second century AD, roughly 1,880 years ago, Ptolemy estimates in \emph{Almagest} VI.6 the shortest interval of seven
lunations as $205$ days and $12$ hours. His argument requires the Moon to
be north of the ecliptic at both conjunctions. To make both eclipses
possible he seeks a combined southward displacement exceeding
$1^\circ25'$. At the parallel of Rhodes he assigns about $46'$ to each
horizon position. The sum clears the threshold by $7'$
\cite[pp.~289--293, especially p.~292]{toomer}.

There is a constraint before the two parallaxes can be added. The same
observer must occupy both proposed positions at the specified times.
Ptolemy takes the twelve hours left over after removing whole days
to mean that one sign rises and the other sets. This works automatically
at the equator. Farther north the length of each half-day depends on the
Sun's declination. A winter morning costs more daylight here than the
summer evening restores.

To our knowledge, this is the first rigorous disproof of Ptolemy's
shortest-interval argument and the first explicit construction of a
successful alternative at Rhodes within a reconstruction of his
astronomical models.

Hour angle is measured westward from local noon. Twelve apparent
solar hours advance it by $180^\circ$. We fix the observer and assume
a level horizon. Section~\ref{scope} varies the clock. Sections~7--9
distinguish conjunctions from visible partial phases.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[night!7] (-6.7,-1.72) rectangle (6.7,0);
\draw[night] (-6.7,0)--(6.7,0) node[above left]{Horizon};
\begin{scope}[xshift=-9mm]
\foreach \x/\col in {-1.808/sea,3.916/sea,0/gray}{
\draw[\col,thick] (\x-1.23,-1.693)--(\x+1.38,1.9);}
\node[rotate=54,fill=white,inner sep=1pt,text=gray!80!black] at (.68,.94){Equator};
\draw[sea,->] (3.916,0)--(4.59,.928);
\draw[sea,->] (-.83,1.347)--(-1.46,.48);
\filldraw[fill=sun,draw=night] (3.916,0) circle (2.7pt);
\node[above left] at (3.916,0){First sunrise};
\draw[sea,fill=white,thick] (-1.808,0) circle (2.7pt);
\node[above left] at (-1.81,0){Second sunset};
\draw[rust,very thick,->] (-1.89,-.113)--(-2.51,-.966);
\fill[rust] (-2.565,-1.041) circle (2.7pt);
\node[left,rust,align=right] at (-2.68,-1.04){After 12 h\\$-4.27^\circ$};
\node[sea,anchor=west] at (5.2,1.56){$d=-13.08^\circ$};
\node[sea,anchor=east] at (-.91,1.56){$f=+6.00^\circ$};
\end{scope}
\end{tikzpicture}
\caption{The sky at Rhodes projected along the east--west axis. The blue
lines are the two daily solar paths seen edge-on. Starting at the first
sunrise, a half-turn in hour angle takes the second Sun past sunset.
The open circle marks the sunset Ptolemy needs. Angles use the first
line of Table~\ref{tab}.}\label{sky}
\end{figure}

\section{An obstruction at every northern latitude}
Let $p$ be geographical latitude, $d,f$ the respective solar declinations,
and $H$ the first hour angle. Write
\[
 S(p,d,H)=\sin p\sin d+\cos p\cos d\cos H .
\]
This is the sine of the altitude, the scalar product of the unit zenith
and solar directions. We take declinations in $[-90^\circ,90^\circ]$.
Write the longitudes as $360^\circ-a$ and $180^\circ-b$. For obliquity $i$,
rotation about the equinoctial axis gives
\[
 \sin d=-\sin i\sin a,\qquad \sin f=\sin i\sin b .
\]

Figure~\ref{sky} fixes the first sunrise. Could starting later save both
events? Imagine extending the first solar direction through the observer
to its antipode. If the first Sun is above the horizon, its antipode
is below it. The second Sun has the antipode's hour angle but lies
farther south, since $f<-d$. At a northern site the visible part of
each hour semicircle extends from the north pole to the horizon.
Moving south from a point on or below the horizon therefore puts the
second Sun strictly below it. The following identity measures this
obstruction without fixing the starting hour.

\begin{theorem}\label{north}
Suppose $0<p\le90^\circ$, $0<i\le90^\circ$ and
$0\le b<a\le90^\circ$. At hour angles $H$ and $H+\pi$ at least one
solar centre lies strictly below the horizon, for every $H$.
\end{theorem}
\begin{proof}
Put $S_1=S(p,d,H)$ and $S_2=S(p,f,H+\pi)$. The diurnal terms cancel,
giving
\begin{equation}\label{eq}
 S_1\cos f+S_2\cos d=\sin p\sin(d+f).
\end{equation}
Since $\sin d<-\sin f\le0$, we have $-90^\circ\le d+f<0$.
The right side is negative and both weights on the left are nonnegative.
\end{proof}

The same identity gives a useful numerical bound. If both altitude
sines are at least $L$, then
\[
 L(\cos d+\cos f)\le \sin p\sin(d+f).
\]
For Toomer's angles at Rhodes this places the lower centre at or below
about $-2.11^\circ$ even when the observer may choose the starting hour.
The strict inequality $a>b$ matters. If $a=b$, the solar directions are
antipodal and the two altitude sines are negatives of one another.
At a first sunrise the other altitude is then exactly zero.

\section{How much does the argument miss by?}
At an ordinary sunrise or sunset the absolute hour angle is
$h(d)=\arccos(-\tan p\tan d)$. The required advance from the first
sunrise to the second sunset is $h(d)+h(f)$. We use $p=36^\circ$ and
$i=23^\circ51'20''$ for the illustrations. Figure~\ref{clock} displays the first case. The gap in minutes of
apparent solar time is four times the shortfall in degrees.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\fill[sea] (0,0) rectangle (5.62,.56);
\fill[sea!72] (5.62,0) rectangle (12.226,.56);
\fill[rust] (12.226,0) rectangle (12.6,.56);
\node[white] at (2.81,.28){First morning $\;5$ h $21$ min};
\node[white] at (8.92,.28){Second afternoon $\;6$ h $18$ min};
\node[above right] at (0,.63){Sunrise};
\node[above] at (5.62,.63){Local noon};
\node[above left] at (12.23,.63){Sunset};
\draw[rust] (12.41,0)--(12.41,-.35)--(11.9,-.35) node[left,rust]{Missing $21$ min $21$ s};
\draw[<->] (0,-.8)--(12.6,-.8) node[midway,fill=white]{Required advance in local time $\;12$ h};
\end{tikzpicture}
\caption{The two half-days at Rhodes joined at local noon. The bar
omits the whole days between events. Durations are rounded independently.
The red segment is the shortfall in apparent solar time.}\label{clock}
\end{figure}
\begin{table}[ht]
\caption{Sunrise to sunset at Rhodes. The last line tests the table
arguments in Rome's note.}\label{tab}
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Reading & $\lambda_1$ & $\lambda_2$ & $h(d)$ & $h(f)$ & Gap (min)\\
\midrule
Toomer, n.~41 & $325.975^\circ$ & $165.025^\circ$ & $80.28^\circ$ & $94.38^\circ$ & 21.36\\
Rome, p.~232 & $326^\circ14'$ & $164^\circ36'$ & $80.35^\circ$ & $94.50^\circ$ & 20.59\\
Literal sign landmarks & $330^\circ$ & $165^\circ$ & $81.37^\circ$ & $94.39^\circ$ & 16.97\\
Rome, p.~234 & $330^\circ$ & $150^\circ$ & $81.37^\circ$ & $98.63^\circ$ & 0.00\\
\bottomrule
\end{tabular}
\end{table}

Toomer's reconstruction takes $65^\circ30'$ plus and minus half of
$203^\circ45'-4^\circ42'$ \cite[p.~292, n.~41]{toomer}.
These angles describe the extremal solar motion over seven \emph{mean}
lunations. Ptolemy shortens that interval by about a day and five
hours. Rome explicitly distinguishes the earlier true conjunction
\cite[p.~232, n.~1]{rome}. We therefore do not identify the first line
of Table~\ref{tab} with a precisely dated eclipse pair. Moving the second
longitude back by $1.2^\circ$ as a sensitivity test gives a gap of
$19.97$ minutes. The next result permits independent variation of both
longitudes.

\section{Allowing the solar limb and an error in the time}
\begin{theorem}\label{region}
Assume
\[
 36^\circ\le p\le90^\circ,\quad 23.8^\circ\le i\le90^\circ,\quad
 30^\circ\le a\le90^\circ,\quad 0\le b\le17^\circ .
\]
If the hour angles are $H$ and $H+\pi+e$ with $|e|\le0.5^\circ$,
one centre lies strictly more than $0.87^\circ$ below the horizon.
\end{theorem}
\begin{proof}
Angles in estimates are in radians. Put $r=\sin(0.87^\circ)$.
Suppose the first altitude sine is at least $-r$. We have
\[
 \sin p\ge0.55,\quad \sin i\ge0.38,\quad \sin a\ge0.50,\quad
 0\le\sin b\le0.303.
\]
For reproducibility, $3<\pi<3.2$ follows by comparing the sines of
$1/2$ and $8/15$ with $1/2=\sin(\pi/6)$. For these comparisons
and the lower bounds at $0.6$ and $0.395$, use
$|\sin x-(x-x^3/6)|\le5|x|^4/96$ for $|x|\le1$.
Thus $\sin d\le-0.19$ and $\sin d+\sin f\le-0.07486$.
In particular $\cos H\ge0$, since otherwise the first centre is too low.

Now $0\le\cos d\le\cos f$ and
$\cos(H+\pi+e)+\cos H\le |e|$ by the cosine difference formula.
Consequently
\begin{align*}
 S_1+S(p,f,H+\pi+e)
 &\le \sin p(\sin d+\sin f)+\cos p\,|e|\\
 &\le -0.55\cdot0.07486+\pi/360 < -2r .
\end{align*}
The last comparison uses $r\le0.87\pi/180$ and $\pi<3.2$.
\end{proof}

The allowance is a geometric parameter. For example, a $16'$ semidiameter
and a stipulated $34'$ lift total $50'$, less than the allowed $52.2'$.
Actual refraction need not obey a universal bound of this kind.

There is a one-sided consequence for Ptolemy's order of events.
For $-\pi/2\le H\le0$ and an afternoon angle $0\le K\le\pi$, if
both centres clear the relaxed threshold, then
\[
 K-H < \pi-\pi/360 .
\]
Indeed, if $K$ were at least $H+\pi-\pi/360$, the second altitude at
that earlier angle would be at least as high, contrary to
Theorem~\ref{region}. Thus even an arbitrarily large delay within
that afternoon cannot rescue the proposed order.

\section{What Pappus checked}
The two parts of the commentary should be read separately. In Rome's
edition, Pappus first puts the conjunctions near the end of Aquarius
and the middle of Virgo \cite[p.~232, lines 10--13]{rome}. He then
distributes the required displacement between the two ends of the
interval. In the numerical check he explicitly equates the end of
Aquarius with the beginning of Pisces. The other entry refers to Virgo
setting \cite[p.~233, lines 13--22, and p.~234, lines 1--2]{rome}.

Rome's note identifies the arguments used to recover the numbers as the
\emph{beginnings} of Pisces and Virgo. He gives $5$ h $25$ min and
$6$ h $35$ min, respectively, with $43'$ south at each end before the
correction \cite[p.~234, n.~1]{rome}. These times add to twelve hours
exactly. The adopted longitudes differ by $180^\circ$. They solve the
timing problem precisely by removing the asymmetry that causes it.
Their directed solar arc is about $19^\circ$ shorter than the
$199^\circ03'$ used for the mean interval. The apparatus records
editorial intervention at the very point where the numbers are given.
It would be unsafe to attribute every step of Rome's reconstruction
to Pappus.

The Basel commentary printed under Theon's name also affirms the
seven-month possibility in connection with the latitude of Rhodes,
then turns to the one-month problem \cite[p.~307, final lines]{basel}.
This passage gives no separate test of the elapsed time. We cite the
printed witness without assuming independent authorship.

There are two close precedents. Rome draws attention to a small
departure from six hours in the adjacent \emph{five}-month argument
\cite[p.~226, n.~1]{rome}. Toomer expresses reservations about
Pappus's numerical verification for seven months
\cite[p.~292, n.~44]{toomer}. Neither note gives the seven-month
exclusion proved here. Voisey independently obtains a sum of
$1^\circ34'43''$ at the two horizons \cite{voisey}. Even exact
local parallax values could not settle whether the horizon positions
belong to the same schedule. The medieval criticisms analysed by
Bellver \cite{bellver} concern the treatment of parallax. Our
joint timing test gives a quantitative obstruction. Theorem~\ref{rhodes}
extends the test to partial phases and supplies a longer pair at Rhodes.
Priority for first noticing a difficulty in the argument remains open.

\section{Which impossibility follows?}\label{scope}
\emph{Choice of clock.}
If $205.5$ denotes uniform mean solar days, the advance in apparent
hour angle must be recomputed. With mean solar rate $n$ in degrees per
day and solar right ascensions $\alpha_j$, it is
\[
 (360^\circ+n)\,205.5+\alpha_1-\alpha_2\pmod{360^\circ}.
\]
Using $n=360^\circ/(365+1/4-1/300)$ and
$\alpha=\operatorname{atan2}(\cos i\sin\lambda,\cos\lambda)$
with the first line of Table~\ref{tab} gives about $184.60^\circ$.
This change worsens the shortfall for the specified sunrise-to-sunset
order. It falls outside the two-sided tolerance in Theorem~\ref{region}.
Indeed the reverse arc is then about $175.40^\circ$, illustrating why
order matters when changing clocks.
At the two reverse-order horizons in the earlier Toomer calculation
one obtains only about $29'$ of combined southward displacement
at $55.9'$ relative parallax, against the required $85'$.

\section{Choosing the two conjunctions}\label{dyn}
There are two questions. Do both eclipses have a visible phase in the
shortest interval? Can a different interval of seven lunations give
two visible eclipses? To separate them we must keep the two local times
linked while varying the initial solar and lunar phases.

\subsection{A reconstruction with free initial phases}
We use the solar eccentric and the simple lunar epicycle appropriate
near syzygy. We extend these motions over the short arcs needed for
the phases. The initial conditions can vary freely. This answers a
geometrical possibility question and supplies no epoch in Ptolemy's
chronology. The construction combines ancient parameters with modern
vector subtraction for parallax. The simple epicycle, the interpolation
of the lunar radius and the constant solar distance are modelling
choices. We make no claim for the complete lunar theory away from
syzygy.

Measure time in mean solar days from a mean conjunction and angles
in degrees. Put $M=7\times29;31,50,8,20$ days, using sexagesimal
fractions. Let $s,l,a,f$ be the daily rates of mean solar longitude,
mean lunar longitude, lunar anomaly and argument of latitude.
The values used are
\[
\begin{array}{ll}
s=0;59,8,17,13,12,31, &l=13;10,34,58,33,30,30,\\
a=13;3,53,56,17,51,59, &f=13;13,45,39,48,56,37.
\end{array}
\]
Write $L,A,F,\Theta$ for the initial common mean longitude, lunar
anomaly, mean argument of latitude and local sidereal angle.
With $e=1/24$, $r=7/80$ and $Q_b(x)=-\arg(1+b\exp(ix))$,
where the exponential uses the indicated degree angle, put
\begin{align*}
 B&=A+at,\qquad q=Q_r(B),\qquad D=59|1+r\exp(iB)|,\\
 \lambda_s&=L+st+Q_e(L+st-65.5^\circ),\\
 \lambda_m&=L+lt+q,\qquad
 \sin\beta=\sin5^\circ\sin(F+ft+q).
\end{align*}
The lunar longitude here is the corrected orbital argument used as
longitude, with latitude added separately. The slight difference
between $(l-s)M$ and $7\times360^\circ$ from the rounded rates is
below $2\times10^{-9}$ degrees. For exact consistency with the two
mean epochs in the search, the second lunar longitude uses
$L+sM+l(t-M)+q$ modulo a turn. The interval calculation below uses this same reset.

\subsection{Which pair is shortest?}
At each epoch a true conjunction is a zero of the unwrapped difference
$\lambda_m-\lambda_s$ relative to that epoch. The derivative of $Q_b$ is
\[
 Q_b'(x)=-\frac{b(\cos x+b)}{1+2b\cos x+b^2}.
\]
It has absolute value at most $b/(1-b)$. Thus the longitude difference
increases by more than $10^\circ$ per day. Since
$|Q_b|\le\arcsin b$ by tangency, each zero lies within $0.75$ day
of its mean epoch.

\begin{proposition}\label{minimum}
For the two mean epochs above, the minimizing pair $(L,A)$ is
unique modulo $360^\circ$ in each coordinate and is given by
\[
 L=425.5^\circ-sM/2,\qquad A=180^\circ-(aM-2520^\circ)/2.
\]
Its length is between $205.50435$ and $205.50440$ days.
\end{proposition}
\begin{proof}
For a fixed arc of length $0<d<360^\circ$, the difference
$Q_b(x+d/2)-Q_b(x-d/2)$ increases strictly with the midpoint $x$ from
$0$ to $180^\circ$. Indeed $Q_b'$ decreases as a function of the
cosine, and the cosine at the later endpoint is smaller. Evenness
of the difference gives both extrema. For an interval $T$ between
the two zeros, apply this fact to $d=sT$ and $d=aT-2520^\circ$.
Both arcs are between zero and a turn throughout $M\pm1.5$ days.
The largest possible gain of lunar over solar longitude, after the
mean epochs are subtracted, is bounded above by
\[
 G(T)=(l-s)(T-M)+
 2Q_r(180^\circ+(aT-2520^\circ)/2)-2Q_e(sT/2).
\]
At any feasible $T$ we need $G(T)\ge0$. The same derivative bounds
give $G'(T)>10$ in degrees per day. The stated $L,A$ make the
equations of the two conjunctions negatives of one another under
$t\mapsto M-t$. Hence the zeros have midpoint $M/2$, and both
extrema are attained simultaneously. Their interval solves $G(T)=0$.
At this length equality requires both extrema. Strict monotonicity
fixes each angular midpoint modulo a turn. The endpoint corrections
are then opposite, so adding the two conjunction equations forces
$t_1+t_2=M$. Thus $L,A$ are fixed as stated, while $F,\Theta$ remain free.
The interval computation brackets the first zero between $0.60488$
and $0.60490$ day by opposite signs, giving the stated bounds.
\end{proof}

\section{A failed pair and a visible pair at Rhodes}
Let $S$ and $N$ be unit vectors in ecliptic coordinates with
longitude and latitude $(\lambda_s,0)$ and $(\lambda_m,\beta)$.
Rotate the unit zenith at latitude $p$ and sidereal angle
$\Theta+(360^\circ+s)t$ into the same frame by $-i$ about the
equinox axis, obtaining $Z$. The apparent directions are those of
\[
 X=S-Z/1210,\qquad Y=N-Z/D.
\]
We adopt radii $R_s=15'40''$ and
$R_m=R_s+(64;10-D)/310$ degrees, the latter linearly interpolated
between the ancient endpoint values. For the distances and sizes see
\cite[pp.~105--106, 110, 125]{neu}. The distance $D$ is in Earth
radii. Refraction is omitted.

\begin{theorem}\label{rhodes}
In this reconstruction the shortest pair admits no two visible
partial phases at any one site from the equator through $49^\circ$ N.
A longer pair admits visible phases at Rhodes, and another does so
at $33^\circ$ N.
\end{theorem}
\begin{proof}
For exclusion we even allow the solar centre down to $-0.87^\circ$.
Necessary conditions for a visible overlap are
\[
 Z\cdot X\ge-0.016,\qquad |X\times Y|\le0.0101.
\]
Indeed $|X|\le1+1/1210$, $|Y|\le1+1/(59(1-r))$ and the sum of
the radii is less than $0.56^\circ$. A displacement of a unit
direction by a vector of length $b<1$ turns it by at most
$\arcsin b$. Thus overlap requires the geocentric separation to be
below $1.7^\circ$. This bounds the longitude difference near
conjunction because the Sun is on the ecliptic. The derivative
bound and the $0.75$-day bound on the zeros place every such phase
within a day of its mean epoch.

The interval calculation covers
$323.62^\circ\le L\le323.64^\circ$ and
$89.63^\circ\le A\le89.65^\circ$, containing the minimizer.
It starts with full turns for $\Theta,F$, the intervals $[-1,1]$
for $t_1,t_2-M$ and $[0,49^\circ]$ for $p$.
A box is rejected when at least one necessary condition fails
throughout it for either event. Otherwise split the widest coordinate
after weighting the five widths in this order by $1,3,400,400,1$.
Both children include the midpoint. All branches close, covering
both orders of observation. Longitude parallax is included in $X,Y$.
For existence use Table~\ref{ex}. Write $x=X/|X|$, $y=Y/|Y|$,
and $V=R_m x+R_s y$. At both instants on every line the interval
calculation verifies
\[
 Z\cdot x>0,\quad Z\cdot V>0,\quad
 |V\times x|<|V|\sin R_s,\quad |V\times y|<|V|\sin R_m .
\]
Both dot products of $V$ with the disc centres are positive. Hence
the direction of $V$ lies above the horizon and strictly inside both
discs. Each line uses a single observer and a single set of initial
conditions throughout the seven lunations.
\end{proof}

\begin{table}[ht]
\caption{Certified examples. Angles are in degrees. The last two columns
are observation times in days from the respective mean conjunctions.}\label{ex}
\centering\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$p$ & $L$ & $A$ & $F$ & $\Theta$ & $t_1$ & $t_2-M$\\
\midrule
36 &322.5&180&161.57&224.33&0.153&$-0.184$\\
36 &322.62363&179.25706&161.56463&222.82721&0.15896&$-0.177$\\
33 &323.4927&179.09375&161.58976&222.40577&0.157&$-0.1756$\\
\bottomrule
\end{tabular}
\end{table}

On the first line the two true conjunctions occur near days
$0.1747$ and $M-0.2070$. The interval is about $206$ days
$8$ hours, almost twenty hours longer than the minimum. At the two
chosen phases the solar altitudes are about $23.05^\circ$ and
$0.78^\circ$. Centre separations of $31.50'$ and $30.67'$ fall
inside respective radius sums of $33.33'$ and $31.33'$.
The second line gives approximately $0.70$ digits at each event,
where one digit is one twelfth of the solar diameter. Its second
Sun is very low. Visibility here means geometrical overlap above an
ideal horizon, with no assumption about naked-eye detection.
At $33^\circ$ N the margins are smaller still. The sums of the
radii exceed the separations by only $0.087'$ and $0.083'$, and the
second solar centre is just $0.033^\circ$ above the horizon.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\node at (0,1.02){\textbf{First event}};
\node at (5.25,1.02){\textbf{Second event}};
\node[anchor=east,align=right] at (-2.18,0){\textbf{Shortest}\\No contact};
\node[anchor=east,align=right] at (-2.18,-3.12){\textbf{Longer}\\Partial phases};
\foreach \u/\v/\dx/\dy/\mr/\alt/\sep in {
0/0/-49.101/-1.075/16.758/4.311/49.11,
5.25/0/49.465/.368/16.759/1.079/49.47,
0/-3.52/-13.406/28.501/17.665/1382.96/31.50,
5.25/-3.52/23.889/19.236/15.668/47.082/30.67}{
\begin{scope}[shift={(\u,\v)}]
\begin{scope}[x=.038cm,y=.038cm]
\pgfmathsetmacro{\xs}{-.5*\dx}
\filldraw[sun!60!black,fill=sun] (\xs,0) circle[radius=.59533cm];
\fill[sea] (-\xs,\dy) circle[radius=\mr*.038cm];
\begin{scope}
\clip (\xs,0) circle[radius=.59533cm];
\fill[rust] (-\xs,\dy) circle[radius=\mr*.038cm];
\end{scope}
\ifdim\alt pt<10pt
\fill[white,opacity=.65] (-52,-\alt) rectangle (52,-20);
\draw[night] (-52,-\alt)--(52,-\alt);
\fi
\end{scope}
\node at (0,-.94){$\sep'$};
\end{scope}}
\end{tikzpicture}
\caption{Apparent discs at Rhodes on a common angular scale. Gold
denotes the Sun, blue the Moon, red their overlap. Numbers give centre
separations. The top row shows one trial near the minimum interval,
with the region below the horizon faded. The lower row uses the first
line of Table~\ref{ex}. Both horizons lie below the frames. The exclusion
for all trials follows from Theorem~\ref{rhodes}.}\label{discs}
\end{figure}
Figure~\ref{discs} shows why the test uses both coordinates of parallax.
In the upper panels the centres are nearly level but separated horizontally
by about $49'$. In the lower right panel the discs overlap by only
$0.66'$ along their line of centres.

\section{What the searches suggest}
\subsection{Ancient parameters}
The differential-evolution search in \texttt{search/phases.py}
varies $L,A$, local sidereal angle and the lunar arc before the
descending node at the first true conjunction. It samples that arc
from $0^\circ$ to $32^\circ$. With the shortest pair fixed, only
the last two variables vary. It maximises the smaller of the two
sampled eclipse magnitudes, counting phases with the apparent
solar centre at or above a level horizon. A three-minute time grid
is used in the optimisation. The location names follow the parallels
of \emph{Almagest} II.6 \cite[pp.~82--89]{toomer}.
For $55^\circ$ we use Britannia following Toomer's discussion of
Brigantium \cite[p.~88, n.~59]{toomer}. The $60^\circ$ row is an extra sample.

\begin{table}[ht]
\caption{Best joint scores found, in digits. A miss is marked none. The shortest pair is timed in mean solar days. The last column gives
the excess over $205$ days for the best pair.}
\label{lat}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Parallel & Latitude & Shortest pair & Best pair & Hours\\
\midrule
Lower Egypt & $30;22^\circ$ & none & none & ---\\
Phoenicia & $33;18^\circ$ & none & $0.1$ & $31.6$\\
Rhodes & $36;0^\circ$ & none & $0.7$ & $31.7$\\
Hellespont & $40;56^\circ$ & none & $1.7$ & $32.0$\\
Middle of Pontus & $45;1^\circ$ & none & $2.4$ & $32.2$\\
Mouths of Borysthenes & $48;32^\circ$ & none & $2.9$ & $32.5$\\
Britannia & $55;0^\circ$ & none & $3.7$ & $32.9$\\
--- & $60;0^\circ$ & $0.2$ & $4.2$ & $33.3$\\
Thule & $63;0^\circ$ & $0.6$ & $4.3$ & $33.5$\\
\bottomrule
\end{tabular}
\end{table}

The search (Figure~\ref{scores}) puts the first positive score near $32.86^\circ$,
one digit near $37.49^\circ$ and two near $42.62^\circ$.
For the shortest pair the estimate rises to $59.50^\circ$ in
mean time. Artificially forcing a half-turn in apparent hour angle
gives about $50.20^\circ$. This changes the clock constraint.
Neither estimate is a sharp bound. A negative search result alone
cannot rule out a brief overlap between grid points.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.335cm,y=.81cm]
\begin{scope}[shift={(-30,0)}]
\fill[sea!7] (30,0) rectangle (49,4.62);
\foreach \y in {0,1,2,3,4}{
\draw[black!19] (30,\y)--(64,\y);
\node[left] at (30,\y){\y};}
\foreach \x in {30,36,42,49,55,60,63}{
\draw (\x,0)--(\x,-.08) node[below]{$\x^\circ$};}
\node[rotate=90] at (27.8,2.3){Joint magnitude (digits)};
\node at (47,-.86){Northern latitude};
\draw[sea,dashed] (49,0)--(49,4.62);
\draw[gray,dotted,thick] (36,0)--(36,4.62);
\node[anchor=west,sea,align=left] at (36.3,3.86){Shortest pair excluded\\through $49^\circ$ N};
\draw[sea,very thick] plot[mark=*,mark size=1.7pt] coordinates {(33.3,.10)(36,.7)(40.933,1.69)(45.017,2.41)(48.533,2.94)(55,3.73)(60,4.15)(63,4.33)};
\draw[sea,dashed] (32.86,0)--(33.3,.1);
\node[sea] at (59,3.29){Any interval};
\draw[rust,very thick] plot[mark=square*,mark size=1.8pt] coordinates {(60,.17)(63,.57)};
\draw[rust,dashed] (59.5,0)--(60,.17);
\node[rust] at (59,1.07){Shortest interval};
\draw (36,.7)--(35.1,1.66) node[above]{Rhodes};
\draw (32.86,0)--(32.18,.65) node[above]{$32.86^\circ$};
\draw (59.5,0)--(57.7,.44) node[left]{$59.50^\circ$};
\end{scope}
\end{tikzpicture}
\caption{The smaller of the two eclipse magnitudes, maximized numerically
at each sampled latitude. Lines join positive search results. Dashed
tails lead to estimated contacts. Only the shaded exclusion for the
shortest pair is certified across a continuous latitude range.}\label{scores}
\end{figure}
\subsection{Modern comparison}
Astronomy Engine \cite{engine} gives 8,560 solar eclipses from
the start of astronomical year $-600$ up to the start of 3000.
The survey selected 348 pairs by a peak separation strictly between
204 and 209.5 days among the next three events. A grid spaced by
$2^\circ$ in latitude and $4^\circ$ in longitude, with ten-minute
time steps, returned 218 pairs with a common site. These counts
describe the grid and the adopted ephemeris.

The lowest northern grid hit was $38^\circ$ for 20 March and
13 October 2387. Refining that pair alone gave a hit at
$37.7^\circ$ N, $158^\circ$ W. NASA lists both as partial eclipses
with lunation numbers 4789 and 4796 \cite{nasa}. Its catalogue
confirms the events and their spacing. The shared location comes
from the survey, which assumes a spherical Earth, a level horizon
and no refraction. Peak times in that survey differ by about
206 days and 8.7 hours. They are distinct from the times of
geocentric conjunction tested above.

\section{Historical scope}
Pliny, \emph{Natural History} II.57 \cite{pliny}, credits Hipparchus with an
interval result. The Latin \emph{solis vero septimo} refers to the
seventh month. Rackham's English gives the elapsed interval as six months.
Neugebauer interprets this as a seven-month interval
\cite[p.~129]{neu}. This possible precedent does not establish that
Ptolemy's particular geometry goes back to Hipparchus.

Neugebauer explicitly sets aside exclusions due to geographical
longitude and time of day \cite[p.~130, n.~3]{neu}. His treatment of
the seven-month case nonetheless assumes sunrise and sunset and
concludes that the pair is possible at Rhodes and farther north
\cite[pp.~132--133]{neu}. His example of 21 January and 14 August
752 (Julian calendar) does admit a common observer in the modern model.
NASA lists the eclipses as nos.~6563 and 6566, with greatest eclipse
in January near $69^\circ$ N, $2^\circ$ E \cite{nasa}. At that site,
ten minutes after the first global peak and twenty-four minutes before
the second in Astronomy Engine, the respective magnitudes are about
$0.21$ and $2.40$ digits. These are samples, not maxima. In both cases
the direction $V$ of Theorem~\ref{rhodes}, formed with the modern
directions and radii, falls inside both discs above the ideal horizon
(\texttt{search/pair752.py}). This high-latitude example does not test
the shortest interval at Rhodes.

Neugebauer gives a true solar arc of $197^\circ50'$ and approximate
endpoints $326^\circ,165^\circ$. Exact centring of that arc about
$65^\circ30'$ instead gives $326^\circ35',164^\circ25'$. The latter agree with the minimising pair to the displayed
precision. The witness for the longer interval repairs the broader
existence argument. It cannot establish Ptolemy's explicit assertion
about the shortest interval.

The distinction is between two questions. Can the shortest pair
work, even if one allows partial phases? Can some pair work at the
same latitude? In the reconstruction the answers at Rhodes are no
and yes. In the sources examined we have found neither a proof
excluding all phases of the shortest pair there nor a longer pair
specified by common initial conditions and two above-horizon overlaps.
The examples establish existence with free initial phases, without
identifying a dated observation or determining a sharp latitude limit.

\appendix
\section{Verification}
The PDF contains the source archive and audit. Run the checks from the
extracted archive root, or from \texttt{anc/} in the arXiv source layout. The figures are
drawn in the source. The script \texttt{positions.py} supplies the
disc offsets in Figure~\ref{discs} in a local tangent plane, with
vertical toward the zenith. With Lean 4.28.0
and Mathlib v4.28.0 run \texttt{lake update}, \texttt{lake exe cache get}
and \texttt{bash verify.sh}. In \texttt{Horizon.lean} the altitude
formula is a definition and the declination relations are hypotheses.
\texttt{family} and \texttt{region} prove Theorems~1 and~2.
\texttt{bound} and \texttt{oriented} give the weighted bound and
afternoon comparison. The audit lists only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The decimal
illustrations in \texttt{angles.py} lie outside Lean.

\par\medskip
Proposition~\ref{minimum} uses an analytic extremum argument and
interval brackets. Theorem~\ref{rhodes} uses separate integer interval
arithmetic. Run \texttt{python3 dynamic.py} with assertions enabled.
The program rotates the ecliptic frame through the negative mean
solar longitude, evaluating the equations by normalising vectors
$(1+b\cos x,-b\sin x)$ without inverse trigonometric functions.
Signs of the ecliptic cross component bracket conjunctions.
The exclusion visits 7,135 boxes. The interval primitives in
\texttt{intervals.py} round outwards to multiples of $10^{-12}$.
They reduce sine arguments to $[-90^\circ,90^\circ]$, include
interior extrema and use a degree-21 polynomial with error at most
$1.58^{23}/23!<10^{-12}$. Square roots use integer square roots.
The exploratory scripts and their logs are in \texttt{search/}.
Their optimisation and ephemeris results are outside the proofs.

\par\medskip
{\footnotesize\noindent\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}


\begin{thebibliography}{9}
\bibitem{bellver} J. Bellver, Ptolemy and J\=abir b. Afla\d{h} on solar
eclipses, \emph{Suhayl} \textbf{21} (2024), 209--340.
\href{https://doi.org/10.1344/SUHAYL2024.21.2}{doi:10.1344/SUHAYL2024.21.2}.
\bibitem{neu} O. Neugebauer, \emph{A History of Ancient Mathematical
Astronomy}, Part One, Springer, Berlin, 1975, pp.~105--110, 125--134.
\bibitem{pliny} Pliny the Elder, \emph{Natural History}, vol.~I,
Books I--II, trans. H.~Rackham, Loeb Classical Library 330,
Harvard University Press, Cambridge, MA, 1938, II.57.
\bibitem{toomer} Ptolemy, \emph{Ptolemy's Almagest}, trans. G.~J. Toomer,
Duckworth, London, 1984, II.6, pp.~82--89, VI.6, pp.~289--293.
\bibitem{rome} A. Rome (ed.), \emph{Commentaires de Pappus et de
Th\'eon d'Alexandrie sur l'Almageste}, I, Pappus d'Alexandrie,
Studi e Testi 54, Biblioteca Apostolica Vaticana, Vatican City, 1931,
pp.~225--234.
\bibitem{basel} Theon of Alexandria (attrib.),
\emph{In Claudii Ptolemaei Magnam constructionem commentariorum
libri XI}, ed. J. Camerarius, Basel, J. Walder, 1538, book VI,
\href{https://archive.org/details/klptolemaioumega00ptol/page/307/mode/1up}{p.~307}.
\bibitem{voisey} J. Voisey,
\href{https://jonvoisey.net/blog/2022/02/almagest-book-vi-solar-eclipses-separated-by-seven-months/}{Almagest Book VI: Solar eclipses separated by seven months},
\emph{Following Kepler}, 5 February 2022 (accessed 30 December 2026).
\bibitem{engine} D. Cross, \emph{Astronomy Engine}, version 2.1.19,
\href{https://github.com/cosinekitty/astronomy}{software repository} (accessed 30 December 2026).
\bibitem{nasa} F. Espenak and J. Meeus, \emph{Five Millennium Catalog of
Solar Eclipses},
\href{https://eclipse.gsfc.nasa.gov/SEpubs/5MKSE.html}{NASA/TP-2009-214174},
2009. Online tables for
\href{https://eclipse.gsfc.nasa.gov/SEcat5/SE0701-0800.html}{701--800}
and \href{https://eclipse.gsfc.nasa.gov/SEcat5/SE2301-2400.html}{2301--2400}.
\end{thebibliography}
\end{document}